\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs,mathtools}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Two residues of a Boolean binomial transform},
 pdfsubject={Rigidity and the exact cutoff for two residue classes}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\ind}{\mathbf1}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Two residues of a Boolean binomial transform\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Align the rows of Pascal's triangle at the left and number
rows and columns from zero. Choose a fixed set of columns.
In each row add the entries in those columns and take the
remainder on division by eight. If exactly two remainders
occur among the rows \(N,N+1,\ldots\), we prove that they
must differ by four. For example, \(0\) and \(4\) can be
the only remainders, but \(4\) and \(5\) cannot.

For every \(h\ge3\) and \(N\ge1\) we prove that the sums from
row \(N\) onwards take at most two values modulo \(2^h\) if
and only if they all agree modulo \(2^{h-1}\). However late
the restriction begins, the pattern of chosen columns must
repeat from column one with a power-of-two period. We determine
the first row from which the restriction holds. Conversely,
given \(N\) and \(h\), we determine how many initial columns
can be chosen freely and how they force all later choices.
\end{abstract}

\section{Choosing columns}

Write Pascal's triangle with the left edges of its rows aligned.
Number rows and columns from zero, so that entry \(j\) of row
\(n\) is \(\binom nj\). Choose a set of columns once and for all.
In each row add the entries in the chosen columns that have
appeared so far.

For example, take columns \(2,3,6,7,10,11,\ldots\), skipping two
and taking two repeatedly. Row five is
\[
                       1,\quad5,\quad\mathbf{10},\quad
                       \mathbf{10},\quad5,\quad1 .
\]
Only columns 2 and 3 contribute, so the sum is \(20\) and the
remainder on division by eight is \(4\). The first ten rows give
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
Row &0&1&2&3&4&5&6&7&8&9\\
Sum &0&0&1&4&10&20&36&64&120&240\\
Residue modulo eight &0&0&1&4&2&4&4&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
From row five onwards the table shows only \(4\) and \(0\).
We will prove that no other remainder ever appears again.
Could we choose columns so that from some row onwards the
only remainders are \(4\) and \(5\), with both occurring?
A remainder counts even if it occurs just once.

At first sight the difference in parity seems easy to arrange.
Column \(n\) first appears in row \(n\), where its entry is
one. Taking or skipping it lets us set the parity of that row
without affecting any earlier sum. In this way we can prescribe
the entire sequence of parities. Yet if we allow only two
remainders modulo eight, the sums must already have the same
remainder modulo four.

Write \(b_j=1\) if we take column \(j\) and \(b_j=0\) if we
skip it. The row sums form the binomial transform
\[
                   G(n)=\sum_{j=0}^n\binom nj b_j .
\]

\begin{theorem}\label{main}
Let \(h\ge3\) and \(N\ge1\) be integers. The following conditions are equivalent.
\begin{enumerate}
\item The residues of \(G(n)\) modulo \(2^h\) for \(n\ge N\) number at most two.
\item All \(G(n)\) for \(n\ge N\) are congruent modulo \(2^{h-1}\).
\end{enumerate}
Under either condition the bits \(b_1,b_2,\ldots\) are periodic from
index one with least period a power of two.
\end{theorem}

This rules out \(4\) and \(5\) modulo eight. More generally,
if two classes occur, their difference is half the modulus.
The next theorem also shows that one of the two must eventually
disappear. We can even pinpoint the first \(N\) for which at
most two classes occur among rows \(N,N+1,\ldots\).

How do we find that row from the column choices? Column zero
contributes one to every sum when chosen. Changing it translates
all the remainders by the same amount, so it cannot affect when
the restriction begins. This lets us extend the repeating choices
on columns \(1,2,\ldots\) back one step to column zero.
The last odd row sum for this periodic extension determines the
cutoff when the period exceeds one.

\begin{theorem}\label{cut}
Suppose the sequence \(b_1,b_2,\ldots\) has least period \(P\), a power of two.
Put \(u_j=b_j\) for \(j\ge1\) and \(u_0=b_P\), and let \(G_u\)
denote the transform of this periodic extension. Then \(G(n)\) tends to \(b_0-b_P\)
modulo every fixed power of two. If \(P>1\), let \(D\) be the last
index with \(G_u(D)\) odd. We have \(P/2\le D<P\), and the two
conditions in Theorem~\ref{main} hold precisely for
\begin{equation}\label{bound}
                          N>D+(h-2)P/2.
\end{equation}
In particular \(P<2N/(h-1)\), and \(D=P/2\) is attainable at each such
period. For a constant positive-index word the conditions hold for all
\(N\ge1\) if the bit is zero, and exactly for \(N\ge h-1\) if it is one.
\end{theorem}

In the example the repeating choices are \(0,0,1,1\) starting
at column zero. Hence \(P=4\) and \(u=b\). The first four sums
are \(0,0,1,4\), and the theorem gives \(D<4\), so \(D=2\).
At \(h=3\) the bound reads \(N>2+2=4\). This proves that the
observed restriction persists from row five onwards.

We can also ask for \emph{all} selections with at most two
remainders modulo eight from row five on. Choose freely
whether to take each of columns zero through three. Each of
the sixteen choices has exactly one continuation. Starting
at column four, take a column precisely when an odd number
of the preceding three were taken (Section~\ref{freedom}).

\subsection{What the extra binary digits do}

The parity transform is classical in the theory of symmetric Boolean
functions. See Canteaut and Videau \cite[Proposition~2 and Section~III]{cv}
on simplified value vectors and Sun et al.\ \cite[Section~2.2]{sun}
on the corresponding binomial basis over residue rings. Kwong
\cite{kwong} studies periods of single columns. Here the input may
involve infinitely many columns and its period is unknown. A single
tail parity gives periodicity by inversion. The challenge is to rule out the possibility that even and odd
sums both keep occurring when only two classes modulo eight
are available.

If the allowed pair has opposite parities, knowing whether a
row sum is odd or even fixes all three of its lowest binary digits.
For example, the residues \(4\) and \(5\) have binary forms
\((100)_2\) and \((101)_2\). We use that fact first on powers of two and then on sums of two
or three powers. One apparent exception survives a surprising number of
these tests. Choosing the positive multiples of three gives exactly the
residues \(4,5\) on all sufficiently large \emph{even} rows. To rule out
a solution on every row we have to see how the tests change on adding
a fixed low offset.

We first isolate the easy periodic calculation. Sections~\ref{places}
and~\ref{zero} reduce the problem to the exceptional case.
Sections~\ref{two}--\ref{finish} resolve it. All finite computations
needed in the last section are included as explicit binary recursions.

\section{How long a periodic input remains visible}

First assume the column choices repeat. We want to locate
the last row at which the sums can still differ modulo
\(2^{h-1}\). We start with parity, where we can recover the
column choices from the sums by the very same operation.

Modulo two the transform is its own inverse, since applying it twice
puts coefficient \(\binom nj 2^{n-j}\) on \(b_j\). Writing
\((1+X)^n\) as a product over the one-bits of \(n\) shows that
\(\binom nj\) is odd precisely when all one-bits of \(j\) occur in \(n\).
In particular, for \(j<P\) this column has period dividing \(P\)
modulo two when \(P\) is a power of two.

If \(G\) is eventually constant modulo two, subtract that constant
from its whole parity sequence. This affects only the zeroth input bit
under inversion. The remaining finite output inverts to a periodic
sequence by the column observation. Thus the choices from column one onwards have
power-of-two period. In the other direction, a periodic input of
period \(P\) from zero has transform eventually zero modulo every
power of two, since on cyclic vectors the operator \(1+T\), with \(T\)
the forward shift, satisfies \((1+T)^P=0\) modulo two.

\begin{proof}[Proof of Theorem~\ref{cut}]
The change at index zero translates every sum by \(b_0-u_0\).
For the periodic extension we want the last nonzero coefficient
of a series modulo successive powers of two. Increasing the
modulus by a factor of two will move that last coefficient
exactly \(P/2\) places when \(P>1\). The ordinary generating
series is
\[
 \sum_{n\ge0}G_u(n)z^n=\frac{A(z)}{1-B(z)},\qquad
 A(z)=\sum_{j<P}u_j z^j(1-z)^{P-1-j},\quad
 B(z)=1-(1-z)^P+z^P .
\]
This follows by summing each column as \(z^j/(1-z)^{j+1}\).
Suppose \(P>1\). Modulo two, \(B=0\), so \(D=\deg(A\bmod2)<P\).
If \(D<P/2\), inversion would give period dividing \(P/2\).

For \(0<j<P\) the coefficient of \(z^j\) in \(B\) has valuation
\(\log_2 P-v_2(j)\), since \(\binom{P-1}{j-1}\) is odd. Each degree
is therefore at most \(P/2\) times its valuation, with equality
only at \(j=P/2\). In \(A(1+B+\cdots+B^s)\) modulo \(2^{s+1}\),
the largest surviving degree is exactly \(D+sP/2\). Indeed a
positive-valuation term of \(A\) has degree \(<P\le D+P/2\).
The unique extremal contribution comes from the degree \(D\)
coefficient and \(s\) middle coefficients of \(B\), giving \(2^s\)
modulo \(2^{s+1}\).

Take \(s=h-2,h-1\). If the earlier of these two last occurrences is
still in the tail, its valuation, the next one's valuation and eventual
vanishing give three different residues modulo \(2^h\). Otherwise the
whole tail vanishes modulo \(2^{h-1}\). The sharp examples follow by
inverting the single odd output at \(P/2\). For \(P=1\) the extension
has transform \(2^nu_0\), giving the stated alternatives.
\end{proof}

It remains to show that any two allowed classes modulo eight force
periodicity. Indeed we may reduce the original two classes to this
modulus, then use Theorem~\ref{cut} at the original precision.

\section{Reading rows by their binary places}\label{places}

We are left with the possibility of two remainders of opposite
parity modulo eight. A useful row is one in which most entries
are divisible by eight. For instance row eight has entries
\[
              1,\ 8,\ 28,\ 56,\ 70,\ 56,\ 28,\ 8,\ 1 .
\]
Only columns \(0,2,4,6,8\) can affect the remainder modulo eight. Modulo
four only \(0,4,8\) matter. The same pattern, with the column
numbers scaled, holds at every sufficiently large power of two.
This is why we organize row indices by the positions of their
ones in binary.

Write \([S]=\sum_{i\in S}2^i\) for a finite set of nonnegative places
and \(\nu(x)\) for the number of ones in the binary expansion of \(x\).
We call places high if all are above a fixed threshold. Unless indicated
otherwise the threshold is independent of their separations.

The factorial valuation gives the binary carry formula
\begin{equation}\label{carries}
 v_2\binom xy=\nu(y)+\nu(x-y)-\nu(x).
\end{equation}
Indeed \(v_2(x!)=\sum_{j\ge1}\lfloor x/2^j\rfloor=x-\nu(x)\).
This is the binary case of Kummer's rule \cite[Section~1]{gran}.
If \(2^i\mid x\) and the valuation is at most \(l\le i\), then
\(2^{i-l}\mid y\), since a lower starting bit would need too many
carries. For \(y<x\) we have \(\nu(y)\le\nu(x)+l-1\), with equality
only when \(x-y\) is a power of two. At equality the subtraction
replaces a place of \(x\) by the \(l\) immediately preceding free
places. For \(l=1\) this lowers a place and for \(l=2\) it splits one.

Assume henceforth that the two classes are of opposite parity.
In particular parity determines the entire residue, even if only one
class actually occurs. Set \(b_0=0\) by translation of the output
classes. For later use put \(p_i=b_{2^i}\), \(t_{ij}=b_{2^i+2^j}\),
allowing \(t_{ii}=p_{i+1}\). A negative subscript denotes zero.
Modulo four,
\[
 (1+X)^{2^i}=1+X^{2^i}+2X^{2^{i-1}}\quad(i>0).
\]
At \(i=0\) omit the last term. Thus the singleton and pair rows are
\begin{align}
 G(2^i)&\equiv p_i+2p_{i-1},\label{single}\\
 G(2^i+2^j)&\equiv p_i+p_j+t_{ij}
       +2(p_{i-1}+p_{j-1}+t_{i-1,j}+t_{i,j-1})\quad(i<j).\label{pair}
\end{align}

\begin{lemma}\label{powers}
The bits \(p_i\) are eventually constant.
\end{lemma}
\begin{proof}
By \eqref{single}, \(p_i\) determines \(p_{i-1}\) on a tail. A
backwards orbit of a map of two points is eventually constant or
alternates, and alternation requires the residues \(1,2\) modulo four.
Suppose they alternate. For adjacent high places \eqref{pair} becomes
\(3+t_{i,i+1}+2(p_{i-1}+t_{i-1,i+1})\), forcing
\(t_{i-1,i+1}=p_i\). For odd gaps at least three it forces
\(t_{i-1,j}=1-t_{i,j-1}\). Induction on the even gap therefore gives
\(t_{ij}=1-p_i\) at every sufficiently high pair of even gap.

Now fix \(i\), starting at zero. In \(\mathbb F_2\) put
\(r_{ij}=t_{ij}+p_i\), with \(r_{-1,j}=0\).
At large \(j\), substitution into \eqref{pair} gives
\[
       r_{i,j-1}=r_{i-1,j}+\ind_{p_j=p_i}r_{ij}.
\]
Indeed an odd sum must be one modulo four and an even sum two.
Inducting on \(i\), the first term eventually vanishes. Every other
step kills the second term regardless of its input. Thus \(t_{ij}=p_i\)
eventually for each fixed \(i\), contradicting the even gaps.
\end{proof}

If necessary complement the bits at all positive indices, replacing \(G(n)\) by
\(2^n-1-G(n)\) and changing the allowed pair. We have now arranged
\begin{equation}\label{normalized}
 b_0=0,\qquad p_i=0\ \text{eventually},\qquad
 G(n)\in\{A,B\}\pmod8\ \text{eventually},\quad A\in\{0,4\},\quad B\text{ odd}.
\end{equation}
The assertion about \(A\) follows from \eqref{single}.

\section{When the even residue is zero}\label{zero}

Take a power of two \(H\) large enough that \eqref{normalized} holds at all indices at least \(H\), including the singleton bits there. Extend the first \(H\)
bits periodically to a word \(u\). It agrees with \(b\) at every power
of two. The transform of \(u\) is zero modulo four from \(2H\) on,
and zero modulo eight from \(3H\) on. If \(A=0\), the transform of
\(b-u\) therefore takes only \(0,B\) modulo four from \(2H\) on and
only \(0,B\) modulo eight eventually.

We want to show that \(b=u\). If the words differ, let \(r\)
be the smallest number of ones in the binary expansion of an
index where they differ. What can the row sums tell us about
the discrepancies at this minimum?

In a row with \(r\) ones in its index, the only discrepancies
that can contribute modulo four, apart from the last entry,
come from lowering one binary place. In a row with \(r-1\)
ones, the only contributions modulo eight come from splitting
one place into two. Both statements follow from the equality
case of \eqref{carries}. Lowering place 5 replaces \(32\) by
\(16\), for example, while splitting it replaces \(32\) by
\(8+16\). We need the parity of the number of discrepancies
reached by each move.

For a binary function \(f\) on \(r\)-sets of places define \(Df\) on
\(r\)-sets by summing \(f\) over the single lowerings. Define \(Lf\)
on \((r-1)\)-sets by summing over replacements of one place \(i\)
by \(i-2,i-1\). Ignore collisions and negative places. Both sums are
in \(\mathbb F_2\).

\begin{lemma}\label{finite}
Let \(r\ge2\). If whenever the largest place is sufficiently large
\[
                 Df(S)=a(S)f(S),\qquad Lf(T)=0
\]
for some binary scalars \(a(S)\), then \(f\) has finite support.
\end{lemma}
\begin{proof}
For pairs the second equation makes every adjacent high pair vanish. Apply the
first at \((i+1,j)\) to kill \((i,j)\) by induction on the gap
when both places are high. Descending through the finitely many smaller
\(i\) gives the same conclusion for each of them at large \(j\).

For \(r\ge3\) first fix the minimum \(i\) and prove vanishing for
large maxima, with a threshold allowed to depend on \(i\). Induct
upwards on \(i\). Moving \(i\) itself gives zero by the earlier minima
or the left boundary. A move of a higher place crossing \(i\) collides
with it. Hence on the other places, starting at \(i+1\), we have
the same system in degree \(r-1\), and induction on \(r\) applies.

Choose a maximum cutoff \(M\) valid at minimum zero and beyond the
equation thresholds. For the bottom \(r-1\) places \(U\) put
\(g(k)=f(U\cup\{k\})\), \(k>\max U\). Induct on the sum of the
places in \(U\). When the minimum is positive, the equation at
\(U\cup\{k+1\}\) reduces for \(k\ge M\) to
\(g(k)=a(U\cup\{k+1\})g(k+1)\). The other terms vanished by the
sum induction. The fixed-minimum argument supplies a terminal zero,
which propagates back to every such \(k\).
\end{proof}

If \(b-u\ne0\), take the least binary weight \(r\) of a discrepancy
and let \(f\) indicate the discrepant \(r\)-sets. Then \(r\ge2\).
On a high-maximum \((r-1)\)-set, the transform difference is even,
hence zero modulo eight. By \eqref{carries} it equals \(4Lf\)
modulo eight. At weight \(r\) it equals the signed input difference
plus \(2Df\) modulo four. If the bit agrees the difference must
vanish modulo four, giving the other hypothesis of Lemma~\ref{finite}.

Take the largest integer \(j\) on this finite discrepant layer and
add its highest power of two to form \(n\). Then \(n\ge2H\), since
\(j\ge H\). Among the lowerings of \(n\), only \(j\) can contribute,
as the others are larger than \(j\). The transform difference is two
modulo four, impossible. Thus \(b=u\) when \(A=0\).

\section{Moving two high places}\label{two}

Now suppose \(A=4\) in \eqref{normalized}. The high powers of
two alone no longer reveal a contradiction. We will compare
a row such as \(2^i+2^j\) with \(m+2^i+2^j\), keeping \(m\)
fixed as the two binary places move upwards. We need to know
what a change in this small offset does to the column choices.
Write
\[
 w_m=b_m,\quad p_m(i)=b_{m+2^i},\quad
 H_m(i,j)=b_{m+2^i+2^j},\quad
 W_m(x)=\sum_{y=0}^x\binom xy b_{m+y}.
\]
Here \(p_0(i)=p_i\), and \(W_m\) is the row sum obtained
by starting the column choices at \(b_m\). For instance,
Pascal's rule gives \(G(1+x)=G(x)+W_1(x)\). In general,
the new offset \(m\) contributes \(W_m(x)\) with coefficient
one, and every other term uses a smaller offset,
\begin{equation}\label{vand}
            G(m+x)=\sum_{t=0}^m\binom mt W_t(x).
\end{equation}
It follows by multiplying the polynomials for \(m\) and \(x\).

\begin{lemma}\label{twolaw}
At any fixed \(m\), the sequence \(p_m(i)\) is eventually periodic
with a power-of-two period. For all sufficiently large \(i,j\) the
values \(H_m(i,j)\) are given by a symmetric table periodic in each
variable with a common power-of-two period, including \(i=j\).
If \(p_t(i)=w_t\) eventually for \(1\le t\le m\), then
\(H_t(i,j)=w_t\) at all high pairs for those offsets.
\end{lemma}

\begin{proof}
For \(x=2^i\) the contribution \(W_t(x)\) modulo four is
\(w_t+p_t(i)+2p_t(i-1)\). In \eqref{vand} the residue is fixed
by its parity. Thus \(p_m(i-1)\) is a function of \(p_m(i)\)
and the lower rows. Induct on \(m\). With periodic forcing the
backward map over one period, at each fixed phase, acts on the set \(\{0,1\}\). Its square is constant
or the identity, giving the stated period.

We next show that simultaneous translation of both places by a fixed
power of two preserves all high pair entries, uniformly in the gap.
Induct on \(m\). The singleton equation modulo eight specifies
\(H_m(i-2,i-1)\) from singleton data and lower rows. Indeed the
nonzero coefficients of \((1+X)^{2^i}\) modulo eight, in units of
\(2^{i-2}\), are \(1,4,6,4,1\) for \(i\ge2\), by squaring
successively. The unknown bit occurs with coefficient four.
For pairs the formula for \(W_t(2^i+2^j)\), \(i<j\), modulo four is
\begin{align}
 &w_t+p_t(i)+p_t(j)+H_t(i,j) \notag\\
 &\qquad +2\big(p_t(i-1)+p_t(j-1)+H_t(i-1,j)+H_t(i,j-1)\big).
 \label{twoform}
\end{align}
In \eqref{vand} this determines \(H_m(i-1,j)\) from smaller gaps.
At gap zero the value is \(p_m(i+1)\). Thus all gaps use the same
translation period as the singleton data and the lower rows.
In this induction the new smallest place is \(i-1\), and all
required places are at least \(i-1\). This keeps the threshold fixed.
The last assertion now follows by the same recursion. Constant rows
\(1,\ldots,m\) solve it, since they contribute multiples of \(2^x\)
and leave precisely \(G(x)\).

To pass to separate periods, take \(i\) in a full period of high
places. For each such \(i\), the singleton rule at offset \(m+2^i\)
gives eventual periodicity in \(j\). Choose one common power of two
divisible also by the translation period. Translating \(i\) back
to its representatives shows that for all sufficiently large
\(j-i\) the entry is a function of the two residues. Extend this
table periodically to all pairs, initially without assuming symmetry.

Induct on \(m\) for this extension. Equation \eqref{twoform} inside
\eqref{vand} holds on the entire periodic table with the specified
pair of output classes modulo four, by taking representatives far
apart. In particular, equal formal arguments in this table
stand for distinct, widely separated places in the same residue
class. We still have to compare the table with the actual collision
at equal places. At a positive gap \(g\), the value \(H_m(i,j-1)\) has coefficient
two and is fixed by the data at gaps \(g,g+1\). Thus agreement with
the actual entries descends to gap zero. At each of these finitely many
steps one can translate both arguments higher to stay above a threshold.
At \(i=j\) the extended expression differs from the actual singleton
formula at \(i+1\) only by \(2(H_t(i-1,i)+H_t(i,i-1))\) at row \(t\).
These terms cancel in the lower rows. Parity gives equality of the
residues, forcing symmetry at gap one in the new row. Subtracting the
transposed formula now proves symmetry at successive gaps, since
agreement at gaps \(g,g-1\) forces agreement at \(g+1\).
\end{proof}

At \(m=0\) the singleton test gives \(t_{i,i+1}=1\) at high places.
Equation \eqref{pair} gives \(t_{ij}=p(j-i)\) there, where over
\(\mathbb F_2\)
\[
 p(0)=0,\quad p(1)=1,\qquad p(g+1)=p(g-1)+\tfrac{B-1}2 p(g).
\]
If \(B\equiv3\bmod4\), this has least period three, impossible by
Lemma~\ref{twolaw} with a fixed first place. Thus \(B\equiv1\bmod4\)
and the high pairs are one exactly at odd gaps.

\section{How to control three places}\label{three}

We need one more place because the split in a row indexed by two powers of two can involve columns whose indices have three one-bits. Here we give the propagation argument
separately. This avoids inferring a common period from separate
eventual periodicities with unbounded thresholds.

Let \(h(i,j,k)\) be symmetric over \(\mathbb F_2\) on high triples,
zero on collisions. Suppose
\begin{equation}\label{back}
 (Dh)(i,j,k)=h(i-1,j,k)+h(i,j-1,k)+h(i,j,k-1)
                  =s(i,j,k)h(i,j,k)
\end{equation}
at all sufficiently high places, with \(s\) symmetric and periodic
in each variable of power-of-two period. The equation on collisions
holds by cancellation. We will have the following two properties.
\begin{enumerate}
\item For fixed sufficiently high \(i\), a symmetric table \(H_i(j,k)\)
of power-of-two period in each variable gives \(h(i,j,k)\) whenever
\(j,k\) are both sufficiently large depending on \(i\). The table
vanishes on the diagonal.
\item For fixed high \(i<j\), the entries are eventually periodic in
\(k\) with power-of-two period.
\end{enumerate}
For a triple of input places minus a periodic reference with the
correct values on collisions, these follow from Lemma~\ref{twolaw},
absorbing one or two places into the low offset. By periodicity
\begin{equation}\label{tableupdate}
 H_{i-1}(j,k)=H_i(j-1,k)+H_i(j,k-1)+s(i,j,k)H_i(j,k)
\end{equation}
for \emph{all} \(j,k\) and every sufficiently large \(i\).

There are three different thresholds here. A fixed minimum gives
a table when the other two places are large enough. A fixed pair
gives a periodic row when the last place is large enough. Neither
alone controls a triple whose three places grow together with
small gaps. The second part of the next lemma supplies precisely
that uniform conclusion from vanishing of the tables.

\begin{lemma}\label{propagate}
Under these assumptions the following rules hold.
\begin{enumerate}
\item If every row \(k\mapsto s(i,j,k)\), \(i<j\), has a zero,
all sufficiently late tables \(H_i\) have one common power-of-two period.
\item If all sufficiently late tables vanish, \(h\) vanishes on all
sufficiently high triples.
\item If \(Dh=0\), then \(h\) vanishes on all sufficiently high triples.
The same conclusion holds if \eqref{back} holds and
\((T_1^l+T_2^l+T_3^l)h=0\) at high places, with \(T_i\) lowering
coordinate \(i\) by one and \(l\) a power of two.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first assertion choose one high starting minimum \(I\).
A common period \(P\) in the last variable suffices at \(i=I\) for
every fixed \(j>I\), by the first property for all large \(j\) and
the second for the finitely many others. Include the period of \(s\).
Induct on \(i+j\) for \(I\le i<j\). For \(i>I\), \eqref{back}
expresses \(h(i,j,k-1)\) as \(s(i,j,k)h(i,j,k)\) plus an eventually
\(P\)-periodic function. Going back \(P\) steps removes the final
input, since there is a zero. This proves eventual \(P\)-periodicity
for each pair. On \(H_i\) it is exact by periodic extension, and
symmetry gives the other variable.

For the second assertion choose \(I\) with all tables zero from \(I\)
onwards. Take \(J>I\) so the actual values at \(I\) vanish when both
other places exceed \(J\). For each \(i\ge I,\ j>\max(i,J)\),
the values vanish for all sufficiently large \(k\) depending on the
pair. Indeed induct upwards on \(i\), starting with arbitrarily large
\(j\) from its zero table, then descending in \(j\) via the equation
at \((i,j+1,k)\). At each fixed minimum \(i>J\) only finitely many
triples can now survive. Choose one maximum cutoff \(M\) at minimum
\(J+1\). As in Lemma~\ref{finite}, induction on \(i+j\) reduces
the equation at \((i,j,k+1)\) to a backwards scalar recursion for
\(k\ge M\), and its terminal zero gives a common cutoff.

For the last assertion the equation with step \(l\) gives a common
period by the first argument, starting with \(l\) consecutive minima.
In the induction the forcing alone gives the value at \(k-l\),
and the first two lowered places may be reordered. On the resulting
tables of common period \(P\) the backward update by \(l\) is the
sum of two translations by \(l\). Its \(P\)-th power is zero, since
both \(P\)-th powers are the identity in characteristic two. Starting
\(lP\) places later proves vanishing of the tables. Now use the second
assertion with the original one-step equation.
\end{proof}

\begin{lemma}\label{paritycase}
Suppose in addition \(Lh=0\) on high pairs and
\(s=w+\ind_{i,j,k\ {\rm all\ of\ one\ parity}}\) for a fixed bit \(w\).
Then \(h\) vanishes on sufficiently high triples.
\end{lemma}
\begin{proof}
Put \(Z=D^2=\sum T_i^2\). It commutes with multiplication by \(s\).
On triples of one parity \(Zh=D(sh)=wDh=w(w+1)h=0\).
Hence \(D(Zh)=wZh\) and \(Z^2h=wZh\).
For \(w=0\) apply Lemma~\ref{propagate} with step four.
For \(w=1\), \(h_1=Zh\) satisfies \(Dh_1=h_1=sh_1\).
The difference \(h-h_1\) satisfies \eqref{back} and is killed
by \(Z\), so vanishes at high places by the same lemma with step two.
The tail properties used here persist under the indicated symmetric
sums of translations, since each fixed row uses only finitely many
translated tables.

Thus \(Dh=h\) high up, and \(h\) is zero on triples of one parity.
We can now work directly with the triples. Choose a common
threshold above which all the equations hold, allowing one extra
place for lowering. Splitting \((i+2,i+3)\) in \(Lh=0\) gives
\(h(i,i+1,i+3)=0\) because the other split collides.
Apply \(Dh=h\) there. The first lowering gives three places of
one parity, the second collides, and hence \(h(i,i+1,i+2)=0\).

Induct on the span \(k-i>2\) for \(i<j<k\). If \(j=i+1\),
split \((i+2,k)\). This gives
\[
             h(i,i+1,k)=h(i+2,k-2,k-1).
\]
The right side collides or has smaller span. If \(j\ge i+2\),
apply \(Dh=h\) at \((i+1,j,k)\). The first lowering gives the
desired triple and every other term has smaller span or collides.
Neither step lowers the minimum in the induction.
\end{proof}

\section{Where the multiples of three fail}\label{finish}

At high places our column choices already mimic a specific
periodic selection. No power of two is a multiple of three,
and \(2^i+2^j\) is a multiple of three precisely when \(j-i\)
is odd. These are exactly the singleton and pair choices forced
by Section~\ref{two}. We first show that this agreement extends
to triples. Then we use offsets to find where the imitation
becomes impossible.

For \(x>0\) put \(u(x)=\ind_{3\mid x}\)
and set \(u(0)=0\). The roots-of-unity filter gives
\[
              G_u(x)=(2^x+2\cos(\pi x/3))/3-1 .
\]
For large even \(x\) this is \(4+u(x)\) modulo eight. The high
singletons and pairs of our input already agree with \(u\).
They force the high triples to agree as well. Indeed let \(h\) be
the difference of the two triple bits modulo two. At such an \(x\)
of weight three the difference of transforms modulo four is the
signed bit difference plus \(2Dh\). The proper lower-weight terms
agree, by \eqref{carries}. The permitted classes modulo four are
\(0,1\), with \(G_u(x)\equiv u(x)\). Hence the signed bit difference
alone gives the required change, so \(Dh=0\).
The two tail properties follow as above, with collisions reducing
to lower weights. Lemma~\ref{propagate} gives agreement.
At a high adjacent pair only weights through three enter modulo eight,
so \(B=5\).

\subsection{The first change of row}

Choose the least \(m>0\) with \(p_m(i)\ne w_m\) infinitely often.
Such an offset exists by fixing one high power of two and moving a
second one through both parities. For \(0<t<m\), the row
\(b_{t+y}\) at high singletons and pairs is constant \(w_t\)
by Lemma~\ref{twolaw}. We show the same on high triples, by induction
on \(t\).

Replace that row by the constant in \eqref{vand} at offset \(t\).
Together with the earlier positive rows it then contributes zero
modulo four on triple arguments and modulo eight on pair arguments.
Indeed the precisions only involve inputs through weight three, by
\eqref{carries}, and the constant transform is a multiple of \(2^x\).
Write \(h\) for the triple discrepancy from \(w_t\) modulo two.
Restoring the true row on a triple changes the residue modulo four by
\[
                (1-2w_t)h+2Dh .
\]
The allowed change is \((1-2u(x))h\). Thus \(Dh=(w_t+u(x))h\)
in \(\mathbb F_2\), with \(u(x)=1\) just when all three places have
one parity. At a pair argument parity is unchanged and the transform
change is \(4Lh\) modulo eight, so \(Lh=0\).
Lemma~\ref{paritycase} gives the assertion.

We have shown that the earlier positive offsets contribute
zero at the precisions we need. The first exceptional offset
therefore has to account for the entire change between
\(G(x)\) and \(G(m+x)\).
For the first exceptional row put \(c(y)=b_{m+y}\), \(W=W_m\).
On high arguments \(x\) we have now shown
\begin{equation}\label{choices}
 W(x)\in\{0,1-2u(x)\}
 \quad\begin{cases}
 \bmod\,8 & \nu(x)=1,2,\\
 \bmod\,4 & \nu(x)=3 .
 \end{cases}
\end{equation}
Indeed \(G(m+x)\) is \(G(x)+W(x)\) at these precisions.
For \(c_i=c(2^i)\) the singleton equation modulo four reads
\(w_m+c_i+2c_{i-1}\in\{0,1\}\). If \(w_m=0\), it forces
\(c_{i-1}=0\). If \(w_m=1\), it forces \(c_{i-1}=c_i\).
By the choice of \(m\), \(w_m=1\) and \(c_i=0\) eventually.

The singleton equation modulo eight now forces adjacent pair bits
zero. For a pair of gap \(a\) denote the bit by \(p(a)\), with
\(p(0)=0\). Its dependence only on the gap follows inductively from
\eqref{twoform}, since
\[
        1+p(a)+2(p(a-1)+p(a+1))\in\{0,(-1)^a\}\pmod4 .
\]
Starting with \(p(0)=p(1)=0\), this gives the repeating row
\begin{equation}\label{prow}
                      p=(0,0,1,1,0,1,1,0).
\end{equation}
Indeed \(p(a+1)+p(a-1)\) modulo two is one at odd \(a\) and
\(p(a)\) at even \(a\).

\subsection{The forced triple table}

Let \(f(i,j,k)=c(2^i+2^j+2^k)\) for \(i<j<k\), and write
\(a=j-i,\ b=k-j\). At a collision, evaluate by ordinary binary
addition. For example \(f(i,i,k)=p(k-i-1)\) when \(k>i+1\),
and it is zero when \(k=i+1\).
Put
\[
 C=1+p(a)+p(b)+p(a+b),\quad u=\ind_{2\mid a,\ 2\mid b},
 \quad E=\sum_{g=a,b,a+b}\big(p(g-1)+p(g+1)\big),
\]
where the three summands are counted with repetitions.
In the expansion of the three binomial factors modulo four, using
one middle term of coefficient two lowers either a pair or a triple.
Thus \(W\equiv C+f+2(E+Df)\pmod4\), this time retaining the
collision values in \(Df\). The requirement in \eqref{choices} is
\(\binom{W(x)}2\equiv uW(x)\pmod2\). Consequently in \(\mathbb F_2\)
\begin{equation}\label{frec}
        Df+s(a,b)f=\binom C2+u C+E,\qquad s(a,b)=C+u\bmod2 .
\end{equation}
No translation invariance of the triple entries is assumed.

The pair sequence in \eqref{prow} repeats after eight steps,
so the known terms in \eqref{frec} depend only on the two
gaps modulo eight. This suggests looking for a solution with
the same property. We will still have to rule out all other
solutions, including ones that depend on the absolute places.
Take \(a,b\) from \(2,\ldots,9\), so each residue occurs
once and no lowering collides. Equation~\eqref{frec} gives
64 binary linear equations for 64 entries. Elimination gives
the array below, displayed in residue order \(0,\ldots,7\).
The proof needs only direct substitution and the separate
argument below forcing agreement with the actual triples.
\[
\begin{array}{c|cccccccc}
 a\backslash b &0&1&2&3&4&5&6&7\\ \hline
0&0&0&0&1&1&0&1&1\\
1&1&1&1&0&1&1&1&0\\
2&1&1&1&1&1&1&0&1\\
3&0&1&1&1&0&1&1&1\\
4&1&0&1&1&0&1&1&0\\
5&1&1&1&0&1&1&1&0\\
6&0&1&1&1&1&1&1&1\\
7&0&1&1&1&0&1&1&1
\end{array}
\]
More specifically, \(F(a,b)\) is invariant under
\((a,b)\mapsto(-a,a+b),(a+b,-b)\), and \(F(0,b)=p(b-1)\).
It therefore has the needed collision values, including
\(F(a,0)=p(a+1)\). For clarity the three entries in \(DF\) are
\(F(a+1,b),F(a-1,b+1),F(a,b-1)\).

Subtract this table from the actual entries. The difference \(h\)
vanishes at collisions and satisfies \eqref{back}. The scalar is symmetric
since \(p(-g)=p(g)\). Each row of \(s\) has a zero. Thus by
Lemma~\ref{propagate} the tables \(H_i\) have a common period \(P\),
which we enlarge to a power of two divisible by eight.
Write \(R_i(a,b)=H_i(i+a,i+a+b)\). Equation \eqref{tableupdate}
now reads \(R_{i-1}=M R_i\), where
\begin{equation}\label{mat}
       (MR)(a+1,b)=R(a-1,b+1)+R(a,b-1)+s(a,b)R(a,b).
\end{equation}

On the eight-by-eight array \(M^{16}=0\). Here is pseudocode for
the entire nilpotence test. All array indices wrap modulo eight.
The symbol xor denotes addition of binary vectors.
\begin{verbatim}
R[a,b] = 1 << (8*a+b)                       for all a,b
repeat 16 times:
    V[a+1,b] = R[a-1,b+1] xor R[a,b-1]      for all a,b
    V[a+1,b] = V[a+1,b] xor R[a,b]          where s[a,b] = 1
    R = V
assert all R[a,b] = 0
\end{verbatim}
Each integer records one row of the corresponding power of \(M\).
The program \texttt{checks/check.py} also verifies the displayed table, symmetries
and scalar row test directly.

For any larger power-of-two period \(P\), the stable image of \(M\) is invariant
under translations by eight in both coordinates. If nonzero, it has
a nonzero subspace fixed by both translations. Indeed the difference
of each translation from the identity is nilpotent, and the two
commute. But \(M\) is invertible on the stable image and preserves
this fixed subspace, contradicting the eight-by-eight test. Thus
\(M\) is nilpotent at the common period. Starting sufficiently far
ahead gives \(R_i=0\) for each high \(i\). Lemma~\ref{propagate}
therefore identifies the actual triples with \(F\), even at small gaps.

\subsection{The contradiction at adjacent places}

For \(x=3\cdot2^i\) the nonzero coefficients modulo eight, in units
of \(2^{i-2}\), are as follows for \(i\ge2\).
\begin{center}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Index in these units&0&1&2&3&4&6&8&9&10&11&12\\
Coefficient&1&4&2&4&7&4&7&4&2&4&1\\
\bottomrule
\end{tabular}
\end{center}
Multiply the singleton polynomials above. At high places this gives
\[
 W(x)\equiv 1+4p(3)+2p(2)+4F(1,2)=3\pmod8 .
\]
But \(u(x)=1\), so the two possibilities in \eqref{choices}
are zero and seven. This excludes \(A=4\), completing the proof of
Theorem~\ref{main}.

\section{How many columns are free?}\label{freedom}

The cutoff can also be read in reverse. Fix the row at which
the restriction starts and ask how much freedom remains in an
infinite selection of columns.

\begin{corollary}\label{free}
For \(h\ge3,\ N\ge1\) put
\[
 t_h(0)=h-2,\qquad
 t_h(d)=d+(h-2)2^{\lfloor\log_2 d\rfloor}\quad(d\ge1),
 \qquad m=\#\{d\ge0:t_h(d)<N\}.
\]
Choose columns \(0,\ldots,m\) arbitrarily. There is exactly one
way to complete the choices so that at most two residues modulo
\(2^h\) occur from row \(N\) on. Thus there are \(2^{m+1}\)
such infinite inputs.
\end{corollary}
\begin{proof}
For a qualifying selection, extend the bits at indices \(j\ge1\)
back to index zero as in
Theorem~\ref{cut}. The parity sequence \(g\) of this extension's
transform is finitely supported. Conversely each finitely
supported binary \(g\) gives exactly one periodic extension by
parity inversion,
\[
                u_j=\sum_{d\ge0}\binom jd g_d\pmod2 .
\]
Indeed its columns have a common power-of-two period, so its
choices at positive indices also determine \(u_0\).

If \(D\ge1\) is the last one of \(g\), Theorem~\ref{cut} gives
\(P/2=2^{\lfloor\log_2 D\rfloor}\). The cutoff is therefore
\(N>t_h(D)\). The same test holds at \(D=0\) by the all-one
case. The zero word always qualifies. Since \(t_h\) is strictly
increasing, exactly \(g_0,\ldots,g_{m-1}\) are free.
The matrix \((\binom jd)_{1\le j\le m,\,0\le d<m}\) has
determinant one. Subtract each preceding row from the next,
working from the bottom up, and expand along the first column
to reduce the size by one. Thus \(u_1,\ldots,u_m\) are also
free. If \(m=0\), equivalently \(N\le h-2\), every \(b_j\) with \(j\ge1\)
is zero. In all cases the actual choice \(b_0\) translates
every row sum by the same amount and is independent.
\end{proof}

\subsection{How to continue the choices}

On the positive columns put \(\Delta b_j=b_{j+1}-b_j\) over
\(\mathbb F_2\). The exact rule is
\[
                  \Delta^m b_j=0\qquad(j\ge1).
\]
Indeed \(\Delta\binom jd=\binom j{d-1}\) for \(d\ge1\), and
the difference of a constant is zero. Thus every qualifying
selection satisfies the rule. For \(m>0\) the two end
coefficients are one, so any \(m\) consecutive bits starting at a positive index
determine a solution both forwards and backwards. Corollary~\ref{free}
already supplies all \(2^m\) solutions on the positive columns.
For \(h=3,\ N=5\) we get \(m=3\), so the rule is
\(b_{j+3}=b_j+b_{j+1}+b_{j+2}\) modulo two. For example the
initial bits \(0,1,1\) on the positive columns generate
\(0,1,1,0,0,1,1,0,\ldots\), as in the opening table.

\subsection{Which other positions work?}

Suppose \(m>0\). We can prescribe the bits at \(m\) distinct
positive positions \(x_1<\cdots<x_m\) freely, with a unique
continuation on the positive columns, exactly when the following
condition holds. For every \(a\ge1\), the numbers of these
positions in the residue classes modulo \(2^a\) differ by at
most one, counting empty classes. Thus any arithmetic progression
of odd step works. For \(m=3\), positions \(1,4,7\) work,
but \(1,2,6\) fail the test modulo four.

This is the prime-power interpolation criterion of Volkov and
Petrov \cite[proof of Lemma~1]{vp} in its local form
\cite[Proposition~2.1]{bfs}. Here is the determinant argument
for our problem. Evaluating the free parity coefficients at
these positions gives a matrix with integer determinant
\[
  \det\left(\binom{x_i}{d}\right)_{1\le i\le m,\,0\le d<m}
      =\frac{\prod_{i<j}(x_j-x_i)}{\prod_{d=0}^{m-1}d!}
\]
by the Vandermonde formula and the leading coefficients
\(1/d!\). We need this integer to be odd. The valuation of
the numerator at two counts, summed over \(a\ge1\), the pairs
agreeing modulo \(2^a\). At each modulus a class of size \(r\)
contributes \(\binom r2\). Moving one point from a largest class
to a smallest one reduces the sum if the sizes differ by at least
two. Thus the stated condition characterizes the minimum at each
modulus. Consecutive positions attain all these minima at once
and their product of differences equals the denominator. This
proves the criterion.

\section{Verification}

From the project directory or the extracted verification archive run
\texttt{python3 checks/check.py}. The program checks \eqref{prow},
\eqref{frec}, the table boundary values, \eqref{mat} and the adjacent
test using integer arithmetic. It also checks the cutoff on all
65,534 labelled words of least period \(2,4,8,16\) at moduli
\(8,16,32,64\). The finite computation in the proof concerns the
eight-by-eight table. The periodic-word tests are illustrations.
The program also checks the recurrence and the residue-class
test of Section~\ref{freedom} on finite examples.

A separate AI reviewer checked the mathematics and exposition
of both ten-page drafts of 2 January 2027, including the shorter
proof of Lemma~\ref{paritycase} and Corollary~\ref{free} in
the second review. The continuation rule and interpolation
argument were supplied in that report and checked by the author.
The exposition was subsequently revised. No formal verification has been performed.


\begin{thebibliography}{9}
\bibitem{bfs} J. Byszewski, M. Fr\k{a}czyk and A. Szumowicz,
\href{https://arxiv.org/abs/1506.02696v3}{Simultaneous \(p\)-orderings and minimising volumes in number fields},
arXiv:1506.02696v3.
\bibitem{cv} A. Canteaut and M. Videau,
\href{https://inria.hal.science/inria-00001148}{Symmetric Boolean functions},
IEEE Trans. Inform. Theory \textbf{51} (2005), 2791--2811.
\bibitem{gran} A. Granville,
\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/granville.pdf}{Arithmetic properties of binomial coefficients. I. Binomial coefficients modulo prime powers},
CMS Conf. Proc. \textbf{20} (1997), 253--276.
\bibitem{kwong} Y. H. H. Kwong,
\href{https://www.mathstat.dal.ca/FQ/Scanned/27-4/kwong.pdf}{Minimum periods of binomial coefficients modulo \(M\)},
Fibonacci Quart. \textbf{27} (1989).
\bibitem{sun} X. Sun, Y. Sun, J. Wang, K. Wu, Z. Xia and Y. Zheng,
\href{https://doi.org/10.4230/LIPIcs.ICALP.2020.100}{On the degree of Boolean functions as polynomials over \(\mathbb Z_m\)},
ICALP 2020, Art. 100.
\bibitem{vp} V. V. Volkov and F. V. Petrov,
\href{https://arxiv.org/abs/1108.3212v1}{On the interpolation of integer-valued polynomials},
J. Number Theory \textbf{133} (2013), 4224--4232.
\end{thebibliography}
\end{document}